\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsthm,mathtools,amssymb,booktabs,array,longtable,enumitem,needspace}
\usepackage{tikz}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{colorlinks=true,allcolors=black,pdfborder={0 0 0},pdfauthor={},pdftitle={Percolating Latin squares and cube dismantling},pdflang={en-CA}}
\definecolor{ink}{gray}{0}
\definecolor{teal}{gray}{0}
\definecolor{tint}{gray}{.93}
\setlist{topsep=4pt,itemsep=3pt}
\newcommand{\projectpart}[2]{\par\Needspace{11\baselineskip}\bigskip\refstepcounter{part}\label{part:#1}%
\pdfbookmark[0]{Part \thepart. #2}{pp-#1}%
{\noindent\small\sffamily PART \thepart\par}\smallskip
{\noindent\LARGE\bfseries #2\par}\medskip
\setcounter{section}{0}\setcounter{subsection}{0}\setcounter{equation}{0}\setcounter{table}{0}\setcounter{figure}{0}}

\newtheorem{notebtheorem}{Theorem}

\newtheorem{notecprop}{Proposition}
\newtheorem{notecthm}[notecprop]{Theorem}

\begin{document}
\pdfbookmark[0]{Project overview}{overview}
{\noindent\LARGE\bfseries Percolating Latin squares and cube dismantling\par}\medskip
{\small \noindent\textbf{AI-generated working draft.} ChatGPT wrote all of the mathematical text. This project is offered through \href{https://proofsandpeople.org/}{\underline{Proofs \& People}} for independent verification. Researchers who verify, develop and rewrite the work are invited to become the co-authors of any resulting publication. Research prompt dates: 8 November 2026 Pacific time (9 November UTC for the counting and convergence prompts).\par}\medskip
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000020}{\underline{Proofs and People project P000020}} to join the team or volunteer to coordinate it.\par}\medskip

A perfect dismantling of $[n]^3$ corresponds to a Latin square whose $n^2$ marked sites percolate under the modified three-neighbour rule. Each newly infected site needs an earlier neighbour in each coordinate direction. The first part asks how often an isotopism class contains a perfect solution and constructs imperfect solutions for all $n\ge3$. The second counts labelled perfect solutions, including $D_7=1{,}973{,}056$. The third studies the growth of $D_n$; convergence of $D_n^{1/n^2}$ remains open. The dismantling correspondence and the isotopism question come from \href{https://arxiv.org/abs/2603.23913}{Bar\'at and Wanless}. The counting question also appears as Problem~7.4 of \href{https://arxiv.org/abs/2209.07594}{Extremal bounds for three-neighbour bootstrap percolation}.

\section*{Contents}
\begin{enumerate}[label=\Roman*.,leftmargin=*,itemsep=2pt,topsep=2pt]
\item \hyperref[part:a]{Perfect and imperfect cube dismantlings} \dotfill\ \pageref{part:a}
\item \hyperref[part:b]{Counting percolating Latin squares} \dotfill\ \pageref{part:b}
\item \hyperref[part:c]{The growth-limit question} \dotfill\ \pageref{part:c}
\end{enumerate}

\begingroup

\projectpart{a}{Perfect and imperfect cube dismantlings}
\section{Cube dismantling and Latin squares}
Barát and Wanless ask in the last paragraph of Section 7 of \emph{A cube dismantling problem related to bootstrap percolation} (J. Stat. Phys. 149 (2012), 754--770) whether most isotopism classes of Latin squares contain a square giving a perfect solution. The answer is \textbf{no}. Let \(D_n\) count labelled perfect solutions and let \(f_n\) be the fraction of isotopism classes containing one. Then \[
  D_n\le R_{n-1}^{\,n},\qquad
  \log f_n=-n^2\log n+O(n^2),
\] where \(R_j\) is the \(j\)th large Schröder number, with \(R_0=1\). In particular, \(D_n\le(3+2\sqrt2)^{(1+o(1))n^2}\). This gives a uniform upper bound for Dukes et al. Problem 7.4.

\hypertarget{a-proof-of-the-isotopism-statement}{%
\subsection{Proof of the isotopism statement}\label{a-proof-of-the-isotopism-statement}}

A perfect solution is the set of \(n^2\) entries of a Latin square, viewed as triples in \([n]^3\). It meets each axis-parallel line exactly once. By Barát--Wanless, the cube can be rebuilt from these entries by balanced moves. Every added cube has an earlier neighbour in each coordinate direction. This is also the modified three-neighbour bootstrap rule of Dukes et al..

Fix any height \(z\) and restrict a successful infection order to that horizontal layer. Every added site has an earlier neighbour in each of the \(x\)- and \(y\)-directions, both in the same layer. Thus its initial permutation matrix fills the \(n\times n\) square even under the ordinary two-neighbour rule. Shapiro and Stephens counted the permutations that fill under this rule: there are \(R_{n-1}\) of them. Since the ordered list of the \(n\) layers determines the entire square, \(D_n\le R_{n-1}^n\). This is an upper bound by counting tuples; no probabilistic independence of layers is involved. Barát and Wanless used a boundary layer to show that most labelled squares fail. Balanced moves are what permit the same restriction in every interior layer.

Let \(L_n\) be the number of labelled Latin squares. Each isotopism class has at most \((n!)^3\) members because rows, columns and symbols can each be permuted independently. There are at most \(D_n\) classes containing a successful square, so \[
   f_n\le \frac{(n!)^3 R_{n-1}^n}{L_n}.
\] The classical van der Waerden bound gives \(L_n\ge (n!)^{2n}/n^{n^2}\). Indeed, after \(j\) rows are chosen the columns and symbols form an \((n-j)\)-regular bipartite graph of allowed choices for the next row; its permanent is at least \(n!((n-j)/n)^n\). Multiplication over \(j=0,\dots,n-1\) proves the bound. Using Stirling's formula and \(R_j=(3+2\sqrt2)^{j+o(j)}\) gives \(\log f_n\le-n^2\log n+O(n^2)\). The cyclic square gives at least one successful class at every order by Barát--Wanless, and there are at most \((n!)^n\) classes by the elementary row count. This gives the reverse bound on the same logarithmic scale.

\hypertarget{a-many-labelled-solutions-on-composite-orders}{%
\subsection{Many labelled solutions on composite orders}\label{a-many-labelled-solutions-on-composite-orders}}

For \(m,k\ge2\), \[
 D_{km}\ \ge\ D_k\,D_m^{k^2}.
\] Choose a perfect solution in the coarse cube \([k]^3\), partition each coordinate into \(k\) consecutive intervals of length \(m\), and put an independently chosen order-\(m\) perfect solution in each of the \(k^2\) occupied blocks. The seed count is \(k^2m^2\). All occupied blocks fill internally. In a coarse infection order, a newly activated block has a full neighbouring block across a face in each of the three directions. Sweep it away from the intersection corner of these three faces in increasing coordinate-distance sum. Each new site has an earlier neighbour in every direction. Distinct choices yield distinct seed sets because the occupied blocks and their individual contents can be recovered from the initial set.

Since \(D_2=2\) and \(D_k\ge1\), \(D_n\ge 2^{n^2/4}\) at every even order. In particular \(\log D_n=\Theta(n^2)\) along the even orders. More generally, \[
 \limsup_{n\to\infty}D_n^{1/n^2}
 =\sup_{m\ge2} D_m^{1/(m^2-1)}.
\] For the lower bound, fix \(m\) and iterate to obtain \(D_{m^j}\ge D_m^{(m^{2j}-1)/(m^2-1)}\). The reverse inequality is immediate from \(D_n\ge1\). This does not give a corresponding lower bound at every prime order or determine a limiting growth rate.

\hypertarget{a-imperfect-solutions-at-every-possible-order}{%
\subsection{Imperfect solutions at every possible order}\label{a-imperfect-solutions-at-every-possible-order}}

Barát and Wanless also ask about the existence of imperfect solutions at all orders. Here a solution has \(n^2\) independent sites and rebuilds under the ordinary three-neighbour rule with exactly three earlier neighbours at each step. A solution is imperfect when some axis-parallel line contains no seed. There is an imperfect solution for \textbf{every \(n\ge3\)}. Orders 1 and 2 have only perfect solutions. This consequence uses the later constructions of Dukes et al..

On any cube a percolating set of size \(n^2\) in the ordinary three-neighbour process gives a legitimate dismantling solution. Put all seeds first in an infection order. Each of the \(n^3-n^2\) nonseeds has at least three earlier neighbours, which accounts for all \(3n^2(n-1)\) edges. Equality forces the seeds to be independent and every nonseed to have exactly three earlier neighbours. Reverse the order of the nonseeds to dismantle.

For \(n\ge7\), put \(a=n-3\). Split each axis into lengths \(a\) and 3. Use an optimal seed set in the \(a\times a\times a\) block and in each of the three \(a\times3\times3\) blocks obtained by choosing the first interval on exactly one axis. All four attain the unrounded edge bound: the cube does by the cyclic solution and the other three do by Dukes et al. Corollary 5.14. The total number of seeds is \(a^2+3(2a+3)=(a+3)^2\). Each of the remaining four blocks has a full neighbouring block on one face in each axis, so the same corner sweep fills it. In one of the \(a\times3\times3\) blocks fix the long coordinate and one short coordinate and run lines in the other short direction. There are \(3a\) such lines but only \(2a+3<3a\) seeds. Some line is empty in this block; its continuation into the adjacent block is also seed-free because that block was left empty. Hence the solution is imperfect.

At orders 3 and 4 imperfect examples are recorded in Barát--Wanless Table 1. At order 6 glue four order-3 solutions by the same construction, using an imperfect solution in at least one block. An empty line in that block continues into an unseeded block. At order 5 take the zero-based triples with \(x+y+z=0\pmod5\), remove \((3,3,4)\) and insert \((1,3,4)\). The line with \(x=3,y=3\) has lost its only seed. The following exact check verifies the ordinary closure of this 25-site set.

\begin{verbatim}
from itertools import product

grid = set(product(range(5), repeat=3))
active = {p for p in grid if sum(p) % 5 == 0}
active.remove((3, 3, 4))
active.add((1, 3, 4))
assert len(active) == 25
while active != grid:
    new = {v for v in grid - active
           if sum(sum(abs(a-b) for a, b in zip(v, w)) == 1
                  for w in active) >= 3}
    assert new
    active.update(new)
\end{verbatim}

The assertion that most ordinary dismantling solutions are imperfect is a different open question.

\textbf{Sources.} \href{https://arxiv.org/html/2603.23913v1}{Barát and Wanless, Theorems 2.2, 4.1, 5.2 and §7}; \href{https://doi.org/10.1137/0404025}{Shapiro and Stephens, Theorem 1}; \href{https://arxiv.org/html/2209.07594v2}{Dukes et al., Corollary 5.14, Lemma 6.1 and Problem 7.4}.
\endgroup

\begingroup
\newcommand{\Z}{\mathbb Z}
\newcommand{\Sep}{\mathrm{Sep}}
\projectpart{b}{Counting percolating Latin squares}
\noindent
Let $D_n$ be the number of labelled sets of $n^2$ sites that percolate in the ordinary $n\times n\times n$ box when each activation requires an infected neighbour along each axis. We give a construction with $2^{(n-3)/2}$ independent choices at every odd order $n\ge5$, an upper bound $\limsup D_n^{1/n^2}<4.77$, and the exact value $D_7=1{,}973{,}056$. The upper bound uses separable permutations and Br\'egman's inequality. The lower bound uses a three-row modification of the cyclic Latin square and an analysis of the infection paths that leave and re-enter those rows. These results leave the order of $\log D_n$ along prime orders undetermined.

\section{Bounds and multiplication}
Use the coordinate set $[n]=\{0,\ldots,n-1\}$. Every axis-parallel line needs a seed: an empty line can never gain its first infection. The cyclic square $z=x+y\pmod n$ percolates \cite{src2}. Hence $n^2$ is the minimum and a set of this size that percolates meets each line once. We count sets on the labelled box as in Problem~7.4 of Dukes et al. \cite{src1}.
\begin{notebtheorem}\label{b-thm:main}
For every $n\ge2$, writing $p$ for its smallest prime divisor, one has
\[
   D_n\ge 2^{n^2/(5p)}.
\]
For even $n$, $D_n\ge 2^{n^2/4}$. For odd $n\ge5$, $D_n\ge2^{(n-3)/2}$. Moreover,
\[
   256^{1/15}\ \le\ \limsup_{n\to\infty}D_n^{1/n^2}
   =\sup_{m\ge2}D_m^{1/(m^2-1)}\ <\ 4.77.
\]
\end{notebtheorem}
For the multiplication inequality, choose a percolating Latin square of order $k$ and replace each occupied cell by a consecutive $m\times m\times m$ block with an independently chosen order-$m$ solution. All occupied blocks fill internally. Whenever a coarse site can be activated, its block meets an already full neighbouring block along one face in each direction. Starting from the corner of these three faces, sweep in increasing sum of distances from the faces. Thus
\[
 D_{km}\ge D_k D_m^{k^2}.                                             \tag{1}
\]
The choices can be recovered by inspecting the blocks. Taking $m=2$ gives the even bound. By Section~\ref{b-sec:odd}, $D_p\ge2^{(p-3)/2}\ge2^{p/5}$ for $p\ge5$. The cases $p=2,3$ follow from $D_2=2$, $D_3=12$. Apply (1) with $m=p$ to obtain the first assertion. Iteration gives $D_{m^j}\ge D_m^{(m^{2j}-1)/(m^2-1)}$. This proves the lower inequality in the limsup identity. The reverse follows by bounding each $D_n^{1/n^2}$ by the displayed supremum. The value $D_4=256$ is from the published enumeration \cite{src1,src2}. The strict upper bound follows in Section~\ref{b-sec:upper}.

In particular every composite $n$ satisfies $D_n\ge 2^{n^{3/2}/5}$, and $\log D_n=\Theta(n^2)$ on the multiples of each fixed integer $m\ge2$. There is also a density-one statement. For $\eta(n)>0$ tending to zero,
\[
   \{n:\log D_n < \eta(n)n^2\}\quad\text{has natural density zero}.
\]
Indeed, for every fixed $P$, sufficiently large exceptional $n$ have no prime divisor at most $P$. Their upper density is at most $\prod_{p\le P}(1-1/p)$, where the product is over primes, and this tends to zero. In particular $\log\log D_n/\log n$ tends to $2$ in natural density. The argument allows the coefficient of $n^2$ to tend to zero.

\section{Independent choices at odd order}\label{b-sec:odd}
Take $n\ge5$ odd and put $h=n-3$. Keep the cyclic seeds in rows $x\ge3$. For each even $e=0,2,\ldots,h-2$, choose either parity class of corners in
\[
 [0,1]\times[e,e+1]\times[e+1,e+2],
\]
and add the two seeds $(2,e,e),(2,e+1,e+3)$. Here and below intervals in the grids are inclusive. In the last three columns use the following table of $z$-values.
\[
\begin{array}{c|ccc}
 &y=h&y=h+1&y=h+2\\\hline
 x=0 & h+1&0&h+2\\
 x=1 & h+2&h+1&0\\
 x=2 & h&h+2&1
\end{array}
\]
In each column the first three rows still use the original set of three cyclic symbols. Each of rows 0 and 1 uses exactly $1,\ldots,h$ in the paired columns, and uses the remaining three symbols in the table. In row 2 the paired columns use the even numbers $0,2,\ldots,h-2$ and the odd numbers $3,5,\ldots,h+1$. The table supplies $h,h+2,1$. This proves the Latin property. In any parity choice each box of side two fills in one step. It therefore suffices to verify percolation for one fixed choice of parity in each box, giving $2^{h/2}$ distinct labelled solutions.

\paragraph{Filling the interface.}
Orient line edges of the original cyclic cube away from the unique seed on the line. Each nonseed has an incoming neighbour along each axis. The orientation is acyclic: in a successful infection order the infected sites on each line always form an interval containing its seed. Thus every edge points towards the later endpoint. We use the known percolation of the cyclic square \cite{src2} here.

Call $E=\{x\ge3\}$ the exterior. Label an interface edge $(2,y,z)(3,y,z)$ by $(y,z)$ and call it outgoing, from the slab into $E$, if
\[
   d=(z-y)\bmod n \ \in\ \{0,1,2\}.
\]
All remaining edges are incoming. These orientations also agree with the changed seed set, since its first three rows use the same three symbols in each column.

The slab can supply $(2,y,z)$ at every outgoing edge with the possible exceptions
\[
 B=\{(1,1),(0,1),(0,2),(n-2,0),(n-1,0),(n-1,n-1)\}.             \tag{2}
\]
Here are the details. For $y=e$ even in the paired columns, the site at $z=e$ is a seed. If $e\ge2$, the site at $z=e+1$ is supported by the full box at $e$ and the seeds $(2,e,e),(2,e-1,e+1)$. For every $e$, $(2,e+1,e+2)$ is supported by that box and the seeds $(2,e+1,e+3),(2,e+2,e+2)$, including when $e+2=h$. If $e\ge2$, these new sites and the full box give $(2,e,e+2)$ and $(2,e+1,e+1)$. The site $(2,e+1,e+3)$ was a seed. In the last three columns first fill $(1,h,h+1)$ from its three neighbouring seeds. Then $(2,h,h+1)$ uses this site and the seeds $(2,h-1,h+1),(2,h,h)$. The site $(2,h,h+2)$ uses it with $(1,h,h+2),(2,h+1,h+2)$; $(2,h+1,h+1)$ uses it with $(1,h+1,h+1),(2,h+1,h+2)$. Inspection of the table gives (2).

\paragraph{Exterior feedback.}
With the available outgoing sites as boundary data, a topological ordering in $E$ activates every exterior vertex except possibly those reachable in $E$ from some $(3,y,z)$ with $(y,z)\in B$. Indeed an exterior vertex with no such ancestor has every required predecessor either available in the slab or earlier in this same order. We claim that the only incoming edge whose exterior endpoint could be so reached is $(1,0)$, and only the start $(3,1,1)$ could reach it.

All starts and their descendants are cyclic nonseeds, since a cyclic seed has no incoming edge. At an endpoint in any coordinate a nonseed cannot follow a directed edge back into the interior along that coordinate. For starts $(3,0,t)$ with $t=1,2$, the $y$-coordinate stays at 0, and $z$ stays at most 2 since the $z$-line seed is $x\ge3$. For $(3,n-1,0)$ and $(3,n-1,n-1)$ the pair $(y,z)$ stays fixed. From $(3,n-2,0)$ we have $z=0$, and $y\ge n-2$ since its line seed $(-x)\bmod n$ is at most $n-3$. In each case all possible $(y,z)$ give outgoing edges when $x=3$. From $(3,1,1)$ we have $y,z\le1$ as long as $3\le x\le n-2$: the $y$-line seed is $n+z-x\ge2$ and the $z$-line seed is $x+y\ge3$, with no wraparound. A path reaching $x=n-1$ cannot return to $x=3$. Among the four pairs $y,z\le1$ the only incoming pair is $(1,0)$. This proves the claim for all odd $n\ge5$.

We can now supply $(2,1,1)$ without using that edge. In layer $x=2$ every diagonal site $(2,y,y)$ for $2\le y\le n-2$ is active by (2). Fill the triangle
\[
   2\le y\le n-2,\qquad 1\le z<y .
\]
Every site in it has support from $x=3$ since $3\le n+z-y<n$ and it is not $(y,z)=(1,0)$. For $z\ge2$, take decreasing $z$, and at fixed $z$ increasing $y$. The neighbours at $(y-1,z)$ and $(y,z+1)$ are available, with the diagonal supplying the boundary. For $z=1$ take decreasing $y$ starting from the seed $(2,n-1,1)$ as boundary support. This yields $(2,2,1)$. The already full first box supplies $(1,1,1)$ and $(2,1,2)$ is active by (2). Thus $(2,1,1)$ can be activated. Applying the exterior topological order again, now omitting this source of possible failures, supplies \emph{all} incoming edges.

\paragraph{Finishing the slab.}
Drop $x$ when referring to positions within a layer. In layer 2 every site has transverse support from layer 3 at incoming pairs. At an outgoing pair it is either a seed or has support from layer 1 in the filled boxes or the final table, except possibly at
\[
 (h,h+1),\quad(h+1,0),\quad(h+2,h+2).
\]
The first of these was already activated. Thus one may run the planar modified process in layer 2 while avoiding the last two sites.

In the rectangle $[1,h]\times[2,h+1]$, the row-2 seeds occupy opposite corners of successive $2\times2$ squares along its diagonal. Each small square fills. Consecutive filled diagonal squares merge: the two complementary rectangles each have a full neighbouring side in both directions and fill by a corner sweep. This fills the rectangle. Adjoin the seed $(h+1,h+2)$ by the same sweep to fill $[1,h+1]\times[2,h+2]$. From the seed $(h+2,1)$, sweep column $z=1$ downwards in $y$ to 1 using support from $z=2$, then sweep row $y=h+2$ upwards in $z$ through $h+1$, using support from $y=h+1$. This fills $[1,h+2]^2$ except $(h+2,h+2)$. From $(0,0)$ sweep first row $y=0$ in increasing $z$ using row 1, then column $z=0$ in increasing $y$ through $h$ using column 1. Layer 2 is full except possibly at $(h+1,0),(h+2,0),(h+2,h+2)$.

Layer 1 now has transverse support everywhere it needs it: the middle of those three positions is its own seed and the other two have layer-0 seeds. We may use the parity with layer-1 entries $e+2,e+1$ in columns $e,e+1$, since the boxes are full under either choice. Its seeds on $[0,h+1]\times[1,h+2]$ are consecutive disjoint adjacent swaps, so that rectangle fills as above. Adjoining $(h+2,0)$ fills layer 1. In layer 0 the canonical row of symbols is $1,2,\ldots,n-2,0,n-1$. The initial increasing run fills its rectangle, then each of the last two singletons is adjoined by the same diagonal corner sweep. Layer 0 is full. In layer 2 fill the three holes in the order $(h+1,0),(h+2,0),(h+2,h+2)$ using the complete layer 1 and the two previously filled sides at each site. The slab is full, so the cyclic topological order fills all remaining exterior sites. This proves the lower bound for odd $n$.

\section{An upper bound from separable rows}\label{b-sec:upper}
Restrict a successful growth order to any coordinate plane. Every activation has both required in-plane neighbours, one on each axis, so the plane's permutation is separable by the Shapiro--Stephens characterization \cite{src3}. Let \(S_j\) be the number of separable permutations, with \(S_1=1\), and write \(S(z)=\sum_{j\ge1}S_jz^j\). The large Schröder formula gives
\[
 S(z)=\frac{1-z-\sqrt{1-6z+z^2}}2,\qquad
 S^{\langle-1\rangle}(y)=\frac{y(1-y)}{1+y}.
\]
We will use only row separability and the ordinary Latin constraint within each column.

\textbf{Splitting each row.} Partition the column positions into windows of fixed width \(h\), leaving any final positions as singleton windows. A positional interval of a permutation is called a common interval if its values form an interval of integers. Within each window take its inclusion-maximal common intervals. They form a partition since singletons are common intervals and the union of two overlapping common intervals is common. Replace the permutation within any of these maximal intervals by an arbitrary separable permutation of its values. The result remains separable by contraction and inflation, and the maximal-interval partition is unchanged. In fact, if a common interval in the new permutation straddled an old boundary, taking the union with every old maximal interval it meets would yield a common interval that was also present before the replacement. This contradicts maximality.

Thus the row permutations are partitioned into classes of size \(\prod S_j\), with one factor for each maximal interval of length \(j\). Consider a product of such row classes. Reveal a Latin completion column by column. At any step the choices form a perfect matching between rows and symbols. In a row with \(v\) positions left in its current maximal interval, at most \(v\) symbols are eligible. Brégman's permanent inequality \cite{src4} bounds the choices by the product, over rows, of \((v!)^{1/v}\). An interval of size \(j\) therefore contributes at most
\[
 B_j=\prod_{v=1}^j (v!)^{1/v}
\]
over all its positions. The bound is independent of earlier choices. Summing over row classes gives \(D_n\le W_{n,h}^n\), where \(W_{n,h}\) sums over individual separable rows the product of \(w_j=B_j/S_j\) for their maximal intervals.

\textbf{Computing \(W_{n,h}\).} Assign signed weights \(\theta(\sigma)\) to separable permutations by induction on their order \(j\). Require that the sum, over all partitions of \(\sigma\) into intervals of positions with consecutive values, of \(\prod_I\theta(\sigma_I)\) equals \(w_j\). Here \(\sigma_I\) is the internal pattern of a part. The partition consisting of the entire permutation defines \(\theta(\sigma)\) once all smaller weights are known. In a general window the same partition sum factors over its maximal common intervals, so it equals their weight product.

Put \(H_j=\sum_{\sigma\in\operatorname{Sep}_j}\theta(\sigma)\) and \(H(z)=\sum_{j\ge1}H_j z^j\). Summing the defining recursion over all separable permutations of order \(j\) and contracting every part gives
\[
 B_j=\sum_{a_1+\cdots+a_s=j} S_s\prod_i H_{a_i},
 \qquad H(z)=\frac{C(z)(1-C(z))}{1+C(z)},\quad C(z)=\sum_{j\ge1}B_jz^j .
\]
Only finitely many coefficients are used; these identities are formal power series identities.

Expand the row's weight by choosing an interval composition within every window. For fixed compositions, contraction leaves an arbitrary separable permutation on the contracted positions; conversely any such permutation and the prescribed internal patterns inflate uniquely. The Schröder moment representation
\[
 S_s=\int_a^b t^{s-1}\frac{\sqrt{(b-t)(t-a)}}{2\pi t}\,dt,\qquad
 a=3-2\sqrt2,\quad b=3+2\sqrt2
\]
holds for \(s\ge1\). For example it follows by Stieltjes inversion from the generating function, whose associated Cauchy transform is \((z-1-\sqrt{(z-a)(z-b)})/(2z)\) with the square root asymptotic to \(z\) at infinity. Thus for \(n=qh+r\), \(0\le r<h\),
\[
 W_{n,h}=\int_a^b t^{r-1} Q_h(t)^q\,\frac{\sqrt{(b-t)(t-a)}}{2\pi t}\,dt,\qquad
 Q_h(t)=[z^h]\frac{1}{1-tH(z)}.
\]
In fact the coefficient formula assigns \(t^s\prod_i H_{a_i}\) to a window broken into \(s\) parts. Taking absolute values under the integral proves
\[
 \limsup_n D_n^{1/n^2}\le \max_{a\le t\le b}|Q_h(t)|^{1/h}.
\]

The maximum occurs at \(t=b\). Indeed,
\[
\frac1{1-tH(z)}=\frac{1+C(z)}{1-(t-1)C(z)+tC(z)^2}.
\]
For \(a\le t\le b\), the two factors of the denominator are \(1-\sqrt{t}e^{\pm i\theta}C(z)\), since \((t-1)^2\le4t\). The coefficient of \(C(z)^j\) in the reciprocal has absolute value at most \((j+1)t^{j/2}\). At \(b\) both factors are \(1-\sqrt{b}C(z)\) and the bound is attained. The coefficients of \(C(z)\) are positive, so coefficientwise comparison gives \(|Q_h(t)|\le Q_h(b)\).

Already \(h=2\) gives the explicit bound \(\sqrt{(3+2\sqrt2)(1+3\sqrt2)}=5.527779\ldots\), using \(Q_2(t)=t^2+(\sqrt2-2)t\). For \(h=15\) the exact rational certificate in the accompanying Python verifier shows \(Q_{15}(b)^{1/15}<4.77\). It encloses \((j!)^{1/j}\) and \(\sqrt{b}=1+\sqrt{2}\) from above and computes the positive coefficient
\[
 [z^{15}](1+C(z))\sum_{j=0}^{15}(j+1)\big(\sqrt b\,C(z)\big)^j.
\]
This proves the asserted bound.

\section{Exact count at order seven}
At orders 1 through 6 the published counts are reproduced in the first six entries below \cite{src1,src2}. The seventh entry comes from two independent exhaustive enumerations supplied with this note.
\[
\begin{array}{c|rrrrrrr}
 n&1&2&3&4&5&6&7\\\hline
 D_n&1&2&12&256&2688&148958&1973056
\end{array}
\]
Both implementations retain only Latin squares whose $3n$ coordinate planes give separable permutations. This condition is necessary, but is insufficient by itself. At order 7 exactly $2{,}832{,}016$ Latin squares pass it, of which $1{,}973{,}056$ fill the cube under the actual infection rule. One search builds successive rows, rejecting any prefix in a column or symbol plane that does not extend to a separable permutation. The other selects an unordered exact cover by separable rows, then enumerates their admissible orders. Each accounts for the multiplicities of its symmetry reductions. Both compute closure with neighbours on the ordinary box.

The results give upper and lower bounds for all $n$, quadratic order of $\log D_n$ on each fixed-divisor subsequence, and an exact expression for its upper exponential rate. The existence of a limit for $D_n^{1/n^2}$, the value of its upper limit, and even the order of $\log D_p$ along primes remain unresolved here.

\normalsize
\section*{Sources and proof ingredients}
\href{https://arxiv.org/abs/2603.23913}{Barát and Wanless} identify perfect dismantlings with a class of Latin squares, use slices to restrict solutions, and enumerate through order six. They distinguish the rarity of individual solutions from their question about isotopism classes. \href{https://arxiv.org/abs/2209.07594}{Extremal bounds for three-neighbour bootstrap percolation} poses the counting question in Problem 7.4.
\par\medskip
The slice estimates use \href{https://doi.org/10.1137/0404025}{Shapiro and Stephens} on percolating permutation matrices. Brégman's permanent bound controls how slices coexist; \href{https://doi.org/10.1006/jcta.1996.2727}{Radhakrishnan} gives an entropy proof of that classical inequality. The proposed additions include the all-slices use of the restriction for isotopism classes and the new finite enumeration.
\endgroup

\begingroup

\projectpart{c}{The growth-limit question}
\noindent
Let $D_n$ count the labelled percolating Latin squares of order $n$ for the modified three-neighbour process. We characterize convergence of $D_n^{1/n^2}$ in terms of prime orders and fixed-prime powers, and equivalently by a one-sided estimate on adjacent orders. For every side length we attain the unrelaxed upper exponential rate as a lower bound for a relaxed count, using $\lceil n^{3/2}\log n\rceil$ auxiliary infections. We do not settle convergence for the original count.

\section{Arithmetic reductions}
In the ordinary box $\{0,\ldots,n-1\}^3$, a site can be infected if it has an infected neighbour along each of the three axes. Each line needs a seed. At size $n^2$ the seeds therefore form a Latin square. The cyclic square $z=x+y\pmod n$ percolates \cite{src2}. The enumeration question was posed as Problem~7.4 in \cite{src1}.

Put $h_n=n^{-2}\log D_n$ and $H=\limsup_{n\to\infty} h_n$. Each slice of a percolating Latin square is separable, so the planar Schröder count \cite{src3} gives a constant upper bound on $h_n$. Inflation gives
\begin{equation}
 D_{km}\ge D_kD_m^{k^2}.                                       \label{c-infl}
\end{equation}
Indeed, replace each of the $k^2$ seeds of a percolating order-$k$ square by a consecutive cube of side $m$ carrying an independently chosen order-$m$ percolating square. These cubes fill. Any block whose coarse vertex can be activated has one full neighbouring face along each axis and fills by a sweep from their common corner. The choices are recoverable from the seed set.

In particular $h_{km}\ge h_m$, so $H=\sup_{m\ge2}h_m$. Iterating (\ref{c-infl}) at a fixed $m$ gives the stronger identity $H=\sup_{m\ge2}(m^2-1)^{-1}\log D_m$. The earlier counting bounds give $\log(256)/15\le H<\log(4.77)$. Along $n=j!$, $h_n\to H$, because each fixed integer eventually divides $j!$. Moreover, no single $m$ attains the supremum with exponent $1/(m^2-1)$. In each order-$m^2$ product counted in (\ref{c-infl}) the first $m$ rows and $m$ columns use only $m$ symbols. In the cyclic square of order $m^2$, they use $2m-1$ symbols, also after any cyclic shift of the symbols. These $m^2$ further solutions \cite{src2} give $D_{m^2}\ge D_m^{m^2+1}+m^2$. It follows that $(m^4-1)^{-1}\log D_{m^2}>(m^2-1)^{-1}\log D_m$.

\begin{notecprop}
For each prime $p$ the limit $H_p=\lim_{a\to\infty}h_{p^a}$ exists, and
\[
 \liminf_{n\to\infty}h_n
 =\min\!\left\{\liminf_{\substack{p\to\infty\\p\text{ prime}}} h_p,\ \inf_{p\text{ prime}} H_p\right\}.
\]
Thus convergence of the full sequence is equivalent to $h_p\to H$ through the primes and $H_p=H$ for every prime $p$.
\end{notecprop}
\begin{proof}
The powers form a bounded nondecreasing sequence. For the upper bound on the full liminf test each subsequence on the right. For the reverse take a sequence $n_j\to\infty$ attaining the full liminf. If its largest prime factors are unbounded, pass to a subsequence on which they tend to infinity and use $h_{n_j}\ge h_{p_j}$. If they are bounded, some fixed prime $p$ occurs with unbounded valuation. Pass to a subsequence on which that valuation tends to infinity and apply the same divisibility inequality to $p^{v_p(n_j)}$.
\end{proof}

\begin{notecprop}
The sequence $h_n$ converges if and only if
\begin{equation}
 \liminf_{n\to\infty}\frac{\log D_{n+1}-\log D_n}{n^2}\ge0.        \label{c-adj}
\end{equation}
Failure of convergence forces both increases and decreases of order $n^2$ in $\log D_n$ between adjacent side lengths, each infinitely often.
\end{notecprop}
\begin{proof}
As $h_n$ is bounded, the expression in (\ref{c-adj}) is $h_{n+1}-h_n+O(1/n)$. Convergence gives the condition. Conversely, choose $m$ with $h_m>H-\epsilon$. The preceding multiple of $m$ is at distance at most $m-1$ from any $n$. Its normalized count is at least $h_m$. For large $n$, each intervening increment is at least $-\epsilon/m$, proving $h_n>H-2\epsilon$.

For the final claim, if $\ell=\liminf h_n<H$, choose $m$ with $h_m>\ell+2\delta$ for some $\delta>0$. Infinitely many $n$ have $h_n<\ell+\delta$, while the preceding and following multiples of $m$ both have values at least $h_m$. In each of those two intervals of length less than $m$, some step has magnitude at least $\delta/m$ in the appropriate direction.
\end{proof}

To see the limitation of inflation alone, take constants $B>C>1$ and an auxiliary sequence $E_n$ equal to $B^{n^2-1}$ on even orders and $C^{n^2-1}$ on odd orders. It obeys $E_{km}\ge E_k E_m^{k^2}$ and has two different normalized limits along the two parities. This example is only a statement about the inequality.

\section{Transferring the count with auxiliary infections}
Let $D_n^{(+b)}$ count the labelled Latin squares $L$ for which the seed set of $L$ together with at most $b$ more sites percolates. We count each such $L$ once. Thus $D_n^{(+0)}=D_n$.
\begin{notecthm}\label{c-relax}
For each fixed $m\ge2$, there is a constant $C_m$ such that
\[
 \liminf_{n\to\infty}\frac{\log D_n^{(+\lceil C_m n^{3/2}\rceil)}}{n^2}
 \ \ge\ h_m.
\]
Consequently for $b(n)=\lceil n^{3/2}\log n\rceil$,
\[
 \liminf_{n\to\infty}\frac{\log D_n^{(+b(n))}}{n^2}\ \ge\ H .
\]
\end{notecthm}
\begin{proof}
Let $t$ be the least integer at least $\sqrt{mn}$ congruent to $n$ modulo $m$, and put $k=(n-t)/m$. Assume $n$ large for the fixed $m$. For $0\le i,j<k$, set
\[
 a_i=\lfloor in/k\rfloor,\quad I_i=[a_i,a_i+m-1],\quad
 J_j=[jm,jm+m-1].
\]
Intervals here contain both endpoints. The $I_i$ are disjoint and the $J_j$ are disjoint. On $I_i\times J_j$ put a Latin square of side $m$ on the cyclic symbol interval
\[
 K_{ij}=a_i+jm+\{0,\ldots,m-1\}\pmod n.
\]
For fixed $i$ these intervals are disjoint as $j$ varies, and for fixed $j$ they are disjoint as $i$ varies. The resulting array is a Latin rectangle on $n-t$ rows and $n-t$ columns.

Each row in $I_i$ misses exactly the cyclic interval of $t$ symbols beginning at $a_i+km$. A fixed symbol is missing from at most $\lceil kt/n\rceil$ row groups: the allowed $a_i$ belong to an interval of $t$ consecutive residues modulo $n$, and the periodically extended sequence $a_i$ meets such an interval in at most that many terms. Indeed $a_i\in[u,u+t)$ is equivalent to $i\in[uk/n,(u+t)k/n)$ for integer $u$. Hence at most
\[
    m\lceil kt/n\rceil\ \le\ m+t-t^2/n\ \le\ t
\]
regular rows miss a given symbol. Each symbol occurs at least $n-2t$ times. Ryser's Latin rectangle completion theorem \cite{src5} gives a Latin completion of order $n$, with the chosen rows restored to their physical positions.

For each $i$ at most one $K_{ij}$ wraps around the endpoints of the ordinary symbol axis. Use a fixed Latin fill at these exceptional blocks. In each remaining physical cube $I_i\times J_j\times K_{ij}$ independently choose any order-$m$ percolating Latin square. This gives at least $D_m^{k^2-k}$ distinguishable completions, and each of those cubes fills internally.

Consider $(i,j)$ with $i+1,j+1<k$, $a_{i+1}=a_i+m$, and the cyclic interval of length $2m$ beginning at $a_i+jm$ nonwrapping. Denote its consecutive halves by $K,K'$. The block $I_i\times J_j\times K'$ has already full neighbouring blocks
\[
 I_{i+1}\times J_j\times K',\qquad I_i\times J_{j+1}\times K',\qquad
 I_i\times J_j\times K .
\]
It therefore fills by a corner sweep. All original cyclic seeds $(x,y,(x+y)\bmod n)$ for $(x,y)\in I_i\times J_j$ are now infected, since their symbols belong to $K\cup K'$.

At most $2nt$ row-column pairs lie outside the chosen groups. At most $t+1$ row groups fail the adjacent successor requirement, including the final group, and there is one final column group. For each row group at most two of the length-$2m$ symbol intervals wrap: starts on the circle are at least $m$ apart, and wrapping starts lie in an interval of $2m-1$ residues. The total number of unaccounted pairs is thus at most $2nt+m^2k(t+4)=O_m(n^{3/2})$. At those pairs add the cyclic seeds as auxiliary infections. The cyclic solution is present and fills the cube. Finally $k/n\to1/m$, and taking the supremum over fixed $m$ proves the second assertion.
\end{proof}

One possible strengthening would suffice for the original limit. For every fixed $m$, suppose each completed square in this construction can be changed to a percolating Latin square by changing entries in only $o(n^2)$ of its prescribed size-$m$ blocks, uniformly over the choices. Arbitrary changes elsewhere are allowed. Take one completion per choice of block fillings. Two choices with the same repaired output can differ on only $o(n^2)$ blocks, since both agree with the output elsewhere in the prescribed blocks. The number of such choices is at most
\[
 \sum_{j\le o(n^2)}\binom{k^2}{j}D_m^j=\exp(o(n^2))
\]
for fixed $m$. The resulting lower bound on $D_n$ would imply $\liminf h_n\ge h_m$ for every $m$, which proves convergence. The construction above controls the number of auxiliary infections; it provides no such repair of the Latin square.
\endgroup

\par\needspace{9\baselineskip}\phantomsection\pdfbookmark[0]{References}{refs}\end{document}